\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},
pdftitle={A power bound for extreme speeds of five planar bodies}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{A power bound for extreme speeds of five planar bodies}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 1, 2027}
\begin{document}
\maketitle
\begin{abstract}
Fix five positive masses in the plane with pair potentials
$-m_i m_j r^{-\alpha}$, $0<\alpha<1$, and a finite time $T>0$.
In any fixed compact set of collision-free initial conditions in the
center-of-mass frame, the Liouville volume of starts for which a body
exceeds speed $W$ during its ordinary motion in $[-T,T]$ is $O(W^{-(1-\alpha)/36})$.
The same bound holds uniformly for unnormalized coarea measure on the regular
part of every energy, angular momentum or joint level (Theorem 1).
This answers Question 2 in the AI-generated preprint sponsored by Ashish Bora.
We adapt OpenAI's Newtonian argument by choosing a separation distance that
controls both the torque before a cluster splits and the deflection afterwards
(Sections 2.2--2.4).
The proof is by hand, with selected estimates checked in Lean.

This work has not yet been reviewed by experts. The proofs, Lean formalization, code and
text were produced by AI models from OpenAI and Anthropic, working
under the author's direction.
\end{abstract}

\section{Introduction}
How large is the set of initial conditions that lead to extreme speeds?
For five Newtonian bodies in the plane, OpenAI
\cite[Theorem 14.1 and Sections 14, 16]{OA} proved a bound of order
$(\log\log W)^{-2}$. For $0<\alpha<1$, the preprint sponsored by
Bora \cite[Theorem 1.1 and Section 8]{B} gives a power bound in three
dimensions and asks in Question 2, ``Does every sub-Newtonian exponent
$\alpha\in(0,1)$ admit polynomial high-speed volume decay $W^{-c(\alpha)}$
for five planar bodies?''
For $0<\alpha<2/3$, \cite[Theorem 1]{G} already implies global existence
for almost every planar initial condition with respect to ordinary volume.
Our power bound gives this conclusion throughout $0<\alpha<1$, even on
the regular parts of the levels below.
\section{The speed estimate}
Fix $m_1,\ldots,m_5>0$. Write $a\wedge b=a_1b_2-a_2b_1$ for planar vectors.
The phase space consists of positions $x_i$ and velocities $v_i$ with
$x_i\ne x_j$ for $i\ne j$ and $\sum m_i x_i=\sum m_i v_i=0$.
A launch is an initial condition for the maximal collision-free motion.
The equations of motion, energy $H$ and angular momentum $J$ are
\[
 U=\sum_{i<j}m_i m_j |x_i-x_j|^{-\alpha},\quad
 \dot x_i=v_i,\quad m_i\dot v_i=\nabla_i U,\quad
 H=\tfrac12\sum m_i|v_i|^2-U,\quad J=\sum m_i x_i\wedge v_i .
\]
For $G=H$, $J$ or $(H,J)$, the regular fiber at $c$ means the part of
$G^{-1}(c)$ where $DG$ has full rank, even if $c$ is a critical value.
In mass-orthonormal Jacobi coordinates the unnormalized coarea measure
there has density $1/\sqrt{\det(DG\,DG^\top)}$ against surface measure.
\begin{theorem}\label{thm:main}
Fix $0<\alpha<1$, a compact subset $K$ of this space and $0<T<\infty$.
Let $E_W$ consist of launches in $K$ for which some $|v_i(t)|>W$
at a time $t\in[-T,T]$ in the maximal ordinary interval of existence.
For all sufficiently large $W$,
\[
                    \nu(E_W)\le C W^{-(1-\alpha)/36}.
\]
Here $\nu$ is centered Liouville volume or its unnormalized coarea
measure on the regular part of any level of $H$, $J$ or $(H,J)$.
The constants depend only on $K,T,\alpha$ and the masses.
\end{theorem}
\begin{proof}
We follow OpenAI's first fast center and two successive splits.
Apart from a set of small volume, a fast trajectory has an initial split.
Unless the centers' straight paths allow a close approach, a group must
expand to a second threshold in one time direction. If it separates
fast enough there and the new paths also stay clear, it can reach
neither endpoint of the segment. We count the exceptional crossings
by flux. This is a hand proof (see Section~3 for the Lean checks).

In scaled units a passage at speed $g$ and impact parameter $d$ can
impart an impulse of order $d^{1-\alpha}/(dg)$. On a box of radius
$O(L)$ we allow $F=L^{1-\alpha}$ in the numerator. This costs one
factor $F$ in excluding passages that can deflect a later one.
Our choice of the second threshold limits the angular momentum
cost of an expanding group to one further factor $F$.

\subsection{Counting crossings}
Enlarge $K$ to a relatively compact open set invariant under velocity
reflection. Consider positive time. By volume \emph{per slab} we
mean launch volume with $H\in I$, $J\in Q$, divided by $|I||Q|$.
Bounds are uniform in bounded intervals $I,Q$ of positive length.
We retain the bounded launch range of energy.
The flow preserves volume and both integrals. Sweeping a
section back for at most $T$ costs at most $T$ times its flux, by the
area formula applied to the flow from the section where defined.
Indeed the forward flow derivative takes the columns of this map
to section tangents and the negative vector field, with determinant
one for the change. In particular, for
a distance constraint one uses circle length times absolute radial
speed in place of planar position area. For a translated circle take the radial speed of the triggering
particle difference, including the translation velocity. We use relative positions and
velocities along binary trees of centers of mass (Jacobi modes), so
there are only fixed mass factors. Tangencies cost zero, as do
simultaneous distinct particle distance hits since their differentials
are independent. Particle distances are analytic on any compact ordinary
segment, hence have finitely many threshold crossings, with identically
constant cases covered by tangency.

Restore all such null sets in the slab bound before passing to levels. Integrate out unwanted constraints using
the bounded ranges at launch. For any remaining map $G$, the launch
event in the enlarged set is open by continuous dependence. On the
regular locus approximate its indicator from below by an increasing
sequence of continuous functions with compact support there. Their
coarea integrals vary continuously in the level by submersion charts.
Shrinking intervals gives the bound at each level for each function,
then monotone convergence gives it for the event. Time reversal reflects $J$.

Set
\[
 W=V^{36},\quad P=V^3,\quad b=P^{-2/\alpha},\quad
 L=V^{1+2/\alpha},\quad F=L^{1-\alpha}.
\]
Use speed, length and time units $V,V^{-2/\alpha},1/L$. Scaled
energy is $O(V^{-2})$. Scaled flux per scaled slab converts to
physical flux per slab by
\[
 V^{8-16/\alpha}L\,V^{-2}V^{2/\alpha-1}=V^{6-12/\alpha}.
\]
The factors account for eight position and eight velocity coordinates,
inverse time, inverse energy and inverse angular momentum, respectively.
Implicit constants may depend on the fixed data of the theorem.

Appendix~\ref{stops} reduces the count, except for physical cost
$O(V^{-3})$ per slab, to an \emph{initial split} on a segment from
launch to the first time two particle distances are at most $b$ in
physical units. From launch through the split all scaled particle
positions are $O(L)$. At the split there are three groups of diameter
$\le 4D$ with center speeds at most one, for a large fixed $D$.
Their sizes are $3,1,1$ or $2,2,1$. One divides into siblings at
distance $\asymp D$ with relative speed $p$, giving sizes $2,1,1,1$.
One of the four centers has speed at least $1/2$. The remaining
binary has length $O((1+p)^{-2/\alpha})$. We keep the original three
groups as \emph{roots} in both time directions. Root volume is phase
volume for their centers in the center-of-mass frame.
\subsection{Free lines}
Index the three pairs of root centers by $i$ and orient each edge.
Write $x_i,u_i$ for the corresponding differences of positions and
velocities. Initially use only labels $(i,0)$. At the second (wide)
split we also use shifts by the new siblings' relative velocity $z$,
with $q=|z|$ and dyadic $M\le 1+q<2M$.
Use a fixed finite set of distinct coefficients $c$
including zero and all signed mass fractions needed to express the
sibling velocities relative to their parent. For $e=(i,c)$ put
\[
 v_e=u_i+cz,\quad g_e=|v_e|,\quad
 a_e=|x_i\wedge v_e|,\quad d_e=a_e/g_e .
\]
The line $x_i+t v_e$ has speed $g_e$ and minimum distance $d_e$
from the origin, so $a_e=g_e d_e$ when $g_e>0$. A zero denominator
fails the test. Single-label tests limit deflection. Products control
how much one passage displaces another.
Index $i$ alone means $(i,0)$. Require for a large fixed $A$
\begin{align}
 d_e\min(1,g_e^2)&>AF\quad(\text{all }e),& a_e a_f&>ALF\quad(e\ne f).\label{plain}
\end{align}
When using shifts require also
\begin{equation}\label{shift}
 d_e>AFM/q,\quad a_e>AF/q\quad(\text{all }e),\quad
 q a_j a_{(i,c)}>ALF\quad(c\ne0,\ \text{all root edges }j).
\end{equation}
On $O(L)$ positions and bounded root
velocities the root volume per interval length of root angular momentum
is $O(L^3)$. Failures cost only $O_A(L^2 F\log^3 L)$, including
integration against $d^2z/M^2$ when using shifts (Appendix~\ref{area}).

Here is the comparison behind these tests. Put
$l_e(s)=|x_i+(\tau+s)v_e|$, where $\tau\ge0$ and $l_e(0)\lesssim L$.
For $s\ge0$ the impulse and displacement from a force bounded by
$l_f^{-1-\alpha}$ satisfy
\begin{align}
 \int_0^s l_f^{-1-\alpha}\dd t
 &\lesssim d_f^{-\alpha}/g_f\lesssim F/a_f\lesssim g_e/A,
 \label{imp}\\
 \int_0^s(s-t)l_f(t)^{-1-\alpha}\dd t&\lesssim l_e(s)/A.\label{disp}
\end{align}
Indeed integrate along the line and use $d_f\lesssim L$. For distinct
labels use $F/a_f<a_e/(AL)$ and $sg_e\lesssim L+l_e(s)$.
For the same label use $g_e(s-t)\le l_e(s)+l_e(t)$.
Integration along the longitudinal coordinate gives
$\int_0^s l_e^{-\alpha}\dd t\lesssim
\max(L,l_e(s))^{1-\alpha}/g_e$.
Thus the displacement is bounded up to a constant by
\[
 g_e^{-2}\big(F l_e(s)/d_e+\max(L,l_e(s))^{1-\alpha}\big)
 \lesssim l_e(s)/A ,
\]
by \eqref{plain} and $d_e\le\min(CL,l_e(s))$.
\subsection{From the initial split to a wide split}
Charge failures of \eqref{plain} at the initial split to the exceptional
root volume above, as allowed by Appendix~\ref{stops}. Otherwise choose
a dyadic $h$. OpenAI uses the minimum of $d_i\sqrt{g_i}$. Here
we use $d_i g_i$ to bound the integrated torque by a constant times
$h$ times the impulse bound. Take
\[
                    h\le\eta\min_i a_i<2h
\]
with $\eta$ small. Then $h\to\infty$, $h\le L$ and $h\le2\eta d_i$.
In a binary root monitor its length, in a triple all three distances
from a particle to the center of the other two. Stop when any of these
distances first reaches $h$, the \emph{wide split}. Until then diameters are at most
$2h$, since in a triple each displacement from its center is a mass
fraction times a monitored vector.

In either time direction for elapsed time $s\le C_0 L$ on our segment
up to this stop, the actual root edges stay within $l_i(s)/2$ of their
free vectors ($\tau=0$, velocities oriented in the chosen direction).
Indeed under this bound particle distances across roots are at least
$l_i/4$, so \eqref{disp} improves the bound by continuity.
By \eqref{imp} individual root velocities change by $O(1/A)$.
Also $a_i(s)\asymp a_i$ for the actual root edges. In the derivative
of their wedge products the force from the same edge contributes in
absolute integral at most $C\int l_i^{-\alpha}\dd t\lesssim
F/g_i\lesssim a_i/A$. Each other edge contributes
$O(LF/a_j)=O(a_i/A)$ since all root positions are $O(L)$.
The internal angular momentum of each root changes by at most
\[
                   C h\sum_i F/a_i\lesssim F
\]
by summing external torques about its center.

We show that some direction reaches the wide split. Choose a small
fixed $\delta>0$. If $p<\delta$, a root retains speed at least $1/4$
in projection on its initial velocity. Follow it backwards. It cannot
reach the slow launch or stay in the $O(L)$ region for $C_0 L$
at this projected speed when $C_0$ is large.

If $p\ge\delta$, choose the direction in which the initial sibling displacement $Y$
and velocity $Z$ have $Y\cdot Z\ge0$. Then
$|Y+sZ|\asymp D+ps$. Until the wide split their actual relative
velocity differs from $Z$ by at most $\epsilon p$ for small fixed
$\epsilon$ and the remaining binary stays shorter than $D/10$. Indeed under these
bounds the distance between siblings is $\gtrsim D+ps$, so the
velocity error is $O(1/(pD^\alpha)+1/A)$ by integration and the
root comparison. Energy forces binary length $O(p^{-2/\alpha})$
since the four centers have kinetic energy $\gtrsim p^2$ and all
other potentials are small. This closes both bounds. Neither endpoint
of the segment is possible since at most one particle distance is small
and the siblings stay fast relative to each other. Their monitored
distance reaches $h$ by time $O(h/p)$ unless another distance gets
there first. Here and below take $D,C_0$ sufficiently large, then
$\eta$ small, then $A$ and finally $V$ large.

At the wide split call the separating groups the new siblings,
with displacement $y$ and velocity $z$, so $|y|=h$, $y\cdot z\ge0$.
The four new centers have kinetic energy $\gtrsim M^2$ and
$1+p\lesssim M$. Indeed in the small-$p$ case a root remains fast.
In the other case the original expanding siblings give the split,
since the tight pair stays small and in a triple the other distances
are bounded by a fixed fraction of the expanding distance plus the
tight length. Indeed for the distance from one member of the tight pair,
the fraction is the lone particle's mass divided by its mass plus
that of the other member. Thus $q\asymp p$ in that case.
By energy some pair has length $r\lesssim M^{-2/\alpha}$.
In a splitting triple it must be the opposite pair to the separating
particle, by the same mass fraction argument. Thus the four centers
are separated by $\gtrsim h$. A tight pair has spin
$O(r^{1-\alpha/2})$ by energy. Initially each root's internal angular
momentum was $O_D(1+p)$ by Jacobi decomposition. Let $\ell$ be the remaining
binary's signed internal angular momentum, and $\lambda=\mu(y\wedge z)$
that of the siblings, with reduced mass $\mu$. Subtracting $\ell$ from
the splitting root's current internal angular momentum if it contains
the binary gives
\begin{equation}\label{wide}
 |\lambda|\lesssim MF,\qquad h\asymp\min_i a_i(s).
\end{equation}
\subsection{After the wide split}
Defer the slow case $q\le B h^{-\alpha/2}$ to Section~2.5, with $B$
a large fixed constant. For fast separation put $\tau=h/q$ to make
$y-\tau z$ small. We first need $\tau\lesssim L$.
Retrace towards the initial split for time $\epsilon\tau$ or until
getting there, with $\epsilon$ small and the wide memberships fixed. While the siblings stay within
$h/4$ of their wide displacement and the tight pair is shorter than
$h/8$, sibling acceleration is $O(h^{-1-\alpha})$ by the root
comparison. Thus displacement is at most
$\epsilon h+C\epsilon^2 h^{1-\alpha}/q^2<h/4$ and the velocity
change is small compared to $q$. The fast root or $q\asymp p\ge
c\delta$ keeps the pair tight by energy. This proves the bounds
throughout by continuity. Since the initial root diameters were
$O(D)$, the full $\epsilon\tau$ fits in $C_0L$.

For the line tests alone replace each wide-split root position $X$
by $X-\tau U$, keeping its velocity $U$. Denote the resulting edges by
$x_i,u_i$.
This preserves $a_i$, root volume and root angular momentum at fixed
$z,h$. Positions are still $O(L)$. Suppose all tests
\eqref{plain}, \eqref{shift} pass on these data. Each nonsibling
edge among the four centers has a distinct label $e$ and initial
velocity $v_e$. Its displacement at the wide split differs from
$x_i+\tau v_e$ by at most
\[
              C|y-\tau z|\le C\sqrt{2}|y\wedge z|/q
                     \lesssim MF/q ,
\]
using $y\cdot z\ge0$. Thus its error is small compared to $d_e$,
and $l_e(0)\lesssim L$ since $\tau q=h$.

Continue in the chosen direction, restarting time at zero. Compare
the sibling edge with $y+sz$, of length $\asymp h+sq$, and all
others with the lines just specified. Allow errors of one quarter
of the corresponding lengths and binary size up to one eighth of
the shortest comparison length. Then particle distances across
centers are at least half their comparison lengths. Forces from
nonsibling edges give errors controlled by \eqref{imp}, \eqref{disp}
on those lines, and impulse $O(q/A)$ on the sibling edge by
\eqref{shift}. The sibling force gives impulse
$O(h^{-\alpha}/q)=O(q/B^2)$. Its contribution to a nonsibling
relative velocity occurs only for $c\ne0$, and is bounded by
\[
            C F/(q\min_j a_j)\lesssim a_e/(AL)
\]
by \eqref{wide} on the unshifted wedges and the last test of
\eqref{shift}. Multiplying this by $s$ again
gives displacement $O(l_e(s)/A)$.
Thus the position bounds improve, and each relative velocity changes
by a small fraction of its initial magnitude. The largest remains
$\gtrsim M$, so energy keeps the binary of size $O(M^{-2/\alpha})$,
improving the last bound since all comparison lengths are uniformly
large. Take $B$ large before $A$. Continuity gives these conclusions
to the endpoint. They exclude both a slow launch and two short
particle distances. Hence a test must fail.
\subsection{Summing the sections}
For fixed $h,M$, integrate first in the remaining binary at the wide
split. Appendix~\ref{density} gives joint energy and spin density
$O(M^{-1-2/\alpha})$ on a spin interval of length $O(M^{1-2/\alpha})$.
On the sibling circle $y=h(\cos\theta,\sin\theta)$ the flux factor
$|y\cdot z|\dd\theta$ is $|d\lambda|/\mu$ on each of two branches.
Allow the entire range $|\lambda|\lesssim MF$. In the chosen time direction
$J=J_{\rm roots}+\lambda+\ell$. Reflect the angular interval if time
was reversed, then translate it by $-\lambda-\ell$ for $J_{\rm roots}$.
Enlarge both spin ranges to the bounds
above before integrating roots and $z$, so at fixed spins this interval
is independent of $z$. Thus including the factor $M^2$ for
normalized $z$ integration we pay
\[
                  O(F M^{3-4/\alpha})
\]
times the restricted root volume per angular interval length.
For fast separation use the shear and the exceptional bound.
For slow separation $M$ is bounded, and at fixed unsheared roots
the $z$ disk costs $O(h^{-\alpha})\lesssim\sum_i a_i^{-\alpha}$.
By Appendix~\ref{area} this costs $O(L^3L^{-\alpha})=O(L^2F)$
in root volume per interval length.

Sum the convergent dyadic series in $M$ and $O(\log L)$ choices of
$h$. Including the initial failures, the total physical bound per
slab is
\[
 O\big(V^{-3}+V^{6-12/\alpha}L^2 F^2\log^4 L\big).
\]
The second power of $V$ before logarithms is
$6-12/\alpha+(4-2\alpha)(1+2/\alpha)
=-2(1-\alpha)(2-\alpha)/\alpha$. Absorbing logarithms gives
$O(V^{-(1-\alpha)})$, proving Theorem~\ref{thm:main}.
\end{proof}

Consequently almost every launch for each measure gives a
global motion. Indeed bounded speeds up to a finite endpoint keep
positions bounded and, by energy, all distances bounded below.
Continuation then applies. Take countable exhaustions in $K$ and $T$.
\section{Verification and reproducibility}
We prove the theorem by hand. Lean checks the free-line integrals
and their displacement bounds, the product estimate for translated
intervals, the concavity integral, and the deduction of the slab
exponent from section estimates. In particular,
\texttt{Planar.slab\_of\_sections} takes the covering and volume
bounds as hypotheses. The dynamical classification, full section
estimates and passage to coarea measures rely on the written proof.
To check the formal parts run \texttt{lake exe cache get} and
\texttt{lake build} in the accompanying Lean project.
\begin{appendices}
\section{Stops and preliminary fluxes}\label{stops}
We adapt OpenAI's stopping and flux estimates to the power law.
In a planar Jacobi mode with position and velocity radii
$R,S$, the angular momentum density is $O(RS)$. Integrate the
transverse velocity at cost inverse radius and then use polar position
area. Two such modes together cost $O((RS)^3)$ per angular interval
length. Bounds are uniform in shifts.

\paragraph{Separated sites.}
Suppose a fixed collection of sites (particles or group centers) interacts by equal and opposite
forces bounded by $C(a+|x_i-x_j|)^{-1-\alpha}$, with $a>0$.
Each velocity varies by $O(a^{-\alpha/2})$ over any interval.
Scale by length $a$ and speed $a^{-\alpha/2}$. Prove the resulting
constant bound allowing any fixed bound $E$ on total absolute external
impulse and dependence on $E$. For one site this is immediate.
Induct on the number $n$ of sites. When $R=\max_{i,j}|v_i-v_j|$
is large, project onto the direction of a pair attaining $R$. Split the
ordered projected velocities at a gap of at least $R/(n-1)$. In either
time direction until any velocity changes by $R/(4n)$ each projected
separation between the two groups
is monotone with speed at least $R/(2n)$. Cross impulses total
$O(R^{-1}\int_\R (1+|t|)^{-1-\alpha}\dd t)$. Apply induction on
each side with allowance $E+1$. This precludes the first such change
for sufficiently large $R$, and gives the claimed bound throughout.
If diameter never exceeds this fixed threshold use the mass average,
whose change is bounded by momentum balance.

\paragraph{Single passage.}
Choose $t_*$ when some speed exceeds $W$. In physical units stop at
the first double encounter (two distinct distances at most $b$) by
$t_*$ or at $t_*$ if there is none. Before the double encounter
replace a pair closer than $b/4$ by its center throughout each such
excursion. All other distances exceed $b$, so the site bound applies
with $a=b$ by the triangle inequality. On entry all speeds are
$O(P)$ by energy, hence site speeds stay $O(P)$. Outside excursions
energy suffices. All positions are $O(P)$ because for
$I=\sum m_i|x_i|^2$ the close pair's internal contribution to
$I'$ is $O(r^{1-\alpha/2})$ at separation $r$ by energy and the rest
is $O(P\sqrt I)$. Integrate the derivative of $\sqrt{1+I}$.

Speed above $W$ requires a distance below $r_*=C W^{-2/\alpha}$
by energy. In the branch without a double encounter count the first
inward crossing of this radius. Integrate the pair's radial velocity against absolute
radial speed at bounded cost per energy interval length by the
quadratic kinetic energy. The transverse velocity costs $O(W)$,
the circle $O(r_*)$. All other modes have positions and velocities
$O(P)$, hence cost $O(P^{10})$ per angular interval length.
This gives $O(W^{1-2/\alpha}P^{10})=O(V^{-6})$.

\paragraph{Position control to a graph stop.}
Consider launches reaching the double encounter. Join particles at
distance at most $D V^{-2/\alpha}$. Stop at the first of three events:
at most two components, a component center of speed at least $V$,
or the double encounter. At a graph change consider both limiting
partitions. In a tie give the double encounter lowest priority.
Initially all particles are separate and
slow. Up to the stop all positions are $O(V)$. Indeed project on any
unit vector, writing $X_i$ for projections. Maximize
$\bar X_S+\nu m_S$ over nonempty subsets, with mass average $\bar X_S$,
mass $m_S$ and $\nu=C D V^{-2/\alpha}$. For a maximizer, removing
$i\in S$ or adding $j\notin S$ gives
\[
 X_i\ge\bar X_S-\nu(m_S-m_i),\qquad
 X_j\le\bar X_S-\nu(m_S+m_j).
\]
The first also holds for singletons. Thus for $C$ large every
maximizer is a union of components. The maximum is locally Lipschitz
with derivative bounded in absolute value by $V$ almost everywhere,
and differs from $\max_i X_i$ by $O(\nu)$. This proves the assertion.

\paragraph{Double encounter first.}
Absent an earlier or simultaneous other stop, the two short edges
give exactly three components, including singletons. Use two internal
modes, the closest pair at distance $\asymp N^{-2/\alpha}$ for dyadic
$N\gtrsim P$, and the other pair or a third particle relative to the
closest pair's center. The latter position lies on a translated circle
of radius $b$ at fixed first position. Speeds are $O(N)$. With
transverse velocities fixed, integration in the two radial velocities
costs a constant per energy interval length by ellipse area, leaving
angular momentum unchanged. Zero position in the second mode can
be discarded as null. The transverse velocities and crossing speed
cost $O(N^3)$. The exterior modes have positions and speeds $O(V)$.
The total physical flux per slab is at most
\[
                 C V^6 b\sum_N N^{3-4/\alpha}
            \lesssim V^6P^{3-6/\alpha}\le V^{-3}.
\]

\paragraph{Merger or fast center first.}
Return to scaled units. At a merger from three components to two,
take the two internal modes of the old components as above, now with
$N\ge1$ dyadic, including bounded separations away from zero in the
first bin. The closest pair is internal (an internal graph edge has
length at most $D$). Both internal positions are bounded, giving
$O_D(N^{-4/\alpha})$ in area. Again the radial velocity integral is
bounded per energy interval length, with transverse velocities and
section speed costing $O_D(N^3)$. The exterior mode joining the merging
groups has position on a translated circle of radius $D$ and bounded
speed. The remaining mode gives angular density $O(L)$. Summing in
$N$ yields physical cost $O_D(V^{6-12/\alpha}L)=O_D(V^{-3})$.

On each interval of fixed partition, component velocities vary by
$O(D^{-\alpha/2})$ by the site estimate. Indeed diameters are at most
$4D$ and intercomponent particle distances at least $D$. With five
components all speeds are $O(D^{-\alpha/2}+V^{-1})$ by energy.
Mergers cannot increase the maximum center speed. Hence if the speed
stop comes first there was a split from three to four components
at or before it, giving a speed at least $1/2$. To see this, trace
back through the current three-component interval if present, which
began at a merger from four, and through the four-component interval.
It cannot have begun by merger from five since the two variation
bounds sum to less than $1/4$ for large $D$.

At this split the old root speeds are at most one. Intergroup potentials
for the four groups are $O(D^{-\alpha})$, and their center kinetic
energy is $\gtrsim (1+p)^2$. Energy gives the claimed binary length,
so the splitting siblings are separated by $\asymp D$. Repeat the
merger count, now with the binary in the first mode and a translated
circle of radius $D$ in the second. This leaves the entire exterior
root volume per shifted angular interval length, with any restriction
on the root data. More precisely take the supremum of that restricted
density over shifts, since the two integrated radial velocities do
not affect the shift and the energy bound for their integral is
uniform in the root data. The same summable $O_D(N^{3-4/\alpha})$
factor multiplies this bound.
\section{Area lost to the line tests}\label{area}
Restrict root positions to $O(L)$ and velocities to $O(1)$.
Divide centered root volume by $L^3$ and the length of an arbitrary
root angular momentum interval, restricting to that interval. Include
$d^2z/M^2$ in the shifted case. All estimates below are uniform in
the interval. Total mass is bounded by the two-mode estimate.
The marginal on one edge is dominated by
$C L^{-2}d^2x_i\,d^2u_i$, using the remaining Jacobi mode.
Thus the cost of $a_i^{-\alpha}$ in this normalized measure is
$O(L^{-\alpha})$, by integrating $|u_i|^{-\alpha}$ and the
negative $\alpha$ power of the transverse position.

For fixed velocities, $d_e\le w$ costs a position fraction
$O(\min(1,w/L))$ in that marginal. With $w=AF\max(1,g_e^{-2})$
integration in $u_i$ costs $O_A((F/L)\log L)$ uniformly in the
translation, by radial integration near zero. For the two extra
single tests use $w=AFM/q$ and $AF/(qg_e)$ respectively.
Both give $O_A(F/L)$ since the inverse planar radii are integrable
and the normalized integral of $1/q$ is $O(1/M)$.

For product tests we use the following uniform estimate.
\begin{lemma}\label{lem:area}
For $R\ge0$, $t\ge0$ and $a,b\in\R$, the area in
$[a,a+R]\times[b,b+R]$ where $|vw|\le t$ is at most
$4t(1+\log^+(R^2/t))$, interpreted as zero when $Rt=0$.
\end{lemma}
\begin{proof}
The zero cases are null and $t\ge R^2$ is immediate. Otherwise
reflect each quadrant to the first. Translating each rectangle
toward the axes only decreases the product, so each contributes
at most $\int_0^R\min(R,t/v)\dd v=t(1+\log(R^2/t))$.
\end{proof}

\paragraph{Different underlying edges.}
Use their two vectors and velocities as coordinates, with position
radii $r,s$ and included angle $\theta$. Angular momentum has the form
$\sum_{k,l=1}^2 B_{kl}x_k\wedge u_l$ with $B$ positive definite
and $B_{12}\ne0$. Indeed $B$ is the inverse Gram matrix of the two
difference forms in mass coordinates. They share one particle of
the three-center system, giving a nonzero off-diagonal entry in the
Gram matrix. The largest velocity coefficient is $\gtrsim\max(r,s)$,
so $|\sin\theta|\le 1/L$ costs $O(1/L)$ after integrating a velocity
component and the positions. Otherwise eliminate a velocity component
longitudinal to its own position. The larger such coefficient has
size $\gtrsim\max(r,s)|\sin\theta|$.
The two transverse components with fixed translations must have
absolute product at most $t=C_A LF(1+1/q)/(rs)$, omitting $1/q$
without shifts. Their area is $O(t\log L)$. This cancels the polar
factor $rs$ up to $O_A(LF(1+1/q)\log L)$. The angular integral
of $1/|\sin\theta|$ costs $O(\log L)$, and
$\int_0^{CL}\int_0^{CL}dr\,ds/\max(r,s)=O(L)$. Dividing by $L^3$
gives $O_A((F/L)\log^2 L)$ after any $z$ integration.

\paragraph{Same underlying edge.}
Use the marginal and write $\xi$ for the longitudinal component of
$z$ along $x_i$. Discard $r=|x_i|\le1$ or $|\xi|\le 1/L$ at cost
$O(1/L)$. The two distinct translations give an invertible fixed
linear change from the transverse components of $u_i,z$ to the two
transverse speeds. These lie in intervals of length $O(M)$ and
their absolute product is at most
$t=C_A LF(1+1/|\xi|)/r^2$. Thus their area is $O_A(t\log(LM))$.
The remaining longitudinal root speed costs a constant. Integrating
in $r,\xi$ gives the bound
\[
  C_A\frac{LF}{L^2 M^2}\log(LM)\log L\,(M+\log(LM))
               \lesssim_A (F/L)\log^3 L .
\]
Summing over the fixed label list proves the asserted exception bound.
\section{Energy and spin at the wide split}\label{density}
Fix the four center positions and velocities, with mutual distances
$\gtrsim h$. Restrict to $r\le C M^{-2/\alpha}$ and total scaled
energy $H\le C M^2$. The pushforward of binary phase volume to
$(H,\ell)$ has density bounded by
\[
           C' M^{-1-2/\alpha}
                    \mathbf1_{\{|\ell|\le C'M^{1-2/\alpha}\}}.
\]
Indeed use units $M^{-2/\alpha},M$ for length and speed.
Volume contributes $M^{2-4/\alpha}$, energy unit $M^2$ and spin
unit $M^{1-2/\alpha}$. In these units write $\rho$ for length,
$w$ for radial speed and $j$ for spin. Energy bounds the relative
speed by $O(\rho^{-\alpha/2})$, so $j$ is bounded.
Polar volume is a constant times $d\rho\,d\theta\,dw\,dj$.
For fixed direction and spin, solve for $w^2$ in terms of energy.
After multiplication by $u=\rho^2$ it has the form
\[
       f(u)=k u^{1-\alpha/2}+u(c+E(\sqrt u))-k'j^2,
                    \qquad k,k'>0 ,
\]
where $c$ is independent of $u$. The first two derivatives of the
external potential term $E$ in $\rho$ are uniformly $o(1)$ since
the other centers recede to infinity in these units. Thus its
contribution to $f''$ is $o(1)(1+u^{-1/2})$, dominated by the
negative term of order $u^{-1-\alpha/2}$. Hence $f''\le-c_0<0$
on $0<u\le C^2$ for large $V$.

The turning set $w=0$ has zero volume. Changing from $w$ to
energy on the two half-lines leaves, up to
constants, $\int_{f>0}du/\sqrt{f(u)}$. On its interval of positivity
$(a,b)$ truncated to this range, concavity gives
$f(u)\ge(c_0/2)(u-a)(b-u)$ by subtracting the parabola and comparing
endpoint values. The integral is therefore uniformly bounded, even
as the interval collapses. Integrating the direction and restoring
units proves the estimate.
\end{appendices}


\begin{thebibliography}{3}
\bibitem{B} AI-generated preprint sponsored by A. Bora,
\emph{Quantitative high-speed volume decay and almost-everywhere global
completeness for the spatial power-law five-body problem},
\href{https://hexagonmath.org/abs/2701.00617v1}{Hexagon 2701.00617v1} (2027).
\bibitem{G} P. Graham, \emph{Singularities are improbable for five Newtonian
bodies in dimensions four to seven},
\href{https://hexagonmath.org/abs/2701.00924v1}{Hexagon 2701.00924v1} (2027).
\bibitem{OA} OpenAI, \emph{Sharp phase-volume thresholds for Newtonian
explosion and superhyperbolic escape},
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/Sharp-phase-volume-thresholds-for-Newtonian-explosion-and-superhyperbolic-escape-December-29-2026/paper.pdf}{preprint} (2026).
\end{thebibliography}
\end{document}